\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,lmodern,microtype,xcolor,fancyhdr,hyperref}
\definecolor{ink}{HTML}{10565C}
\hypersetup{colorlinks=true,allcolors=ink,pdfauthor={Christopher D. Long},pdftitle={Geometric Realization of Half-Spin Representations of Quintic Surfaces}}
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}\newcommand{\qp}{\overline{\Q}_p}
\newcommand{\End}{\operatorname{End}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\Ad}{\operatorname{Ad}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newtheorem{thm}{Theorem}\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\begin{document}
\thispagestyle{plain}
\newcommand{\Hom}{\operatorname{Hom}}\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Spin}{\mathrm{Spin}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\Hdg}{\mathrm{HT}}
\newcommand{\HH}{\mathrm H}
\newcommand{\DR}{\mathrm{dR}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\LS}{\mathcal L}
\newcommand{\T}{\mathcal T}
\newcommand{\OO}{\mathcal O}
\newcommand{\MM}{\mathcal M}
\newcommand{\Bun}{\mathrm{Bun}}
\newcommand{\QC}{\mathrm{QCoh}}
\newcommand{\Vect}{\mathrm{Vect}}
\newcommand{\Loc}{\mathrm{LocSys}}
\newcommand{\sgn}{\mathrm{sgn}}
\newcommand{\bk}{\overline K}
\newcommand{\Spp}{\mathcal S}
\newcommand{\PP}{\mathbb P}
\newcommand{\Gm}{\mathbb G_m}
\begin{center}
{\color{ink}\LARGE\bfseries Geometric Realization of Half-Spin\\[4pt] Representations of Quintic Surfaces\par}
\medskip
{\small Christopher D. Long \quad $\cdot$ \quad Preprint \quad $\cdot$ \quad 30 December 2026}
\end{center}
\begin{abstract}
Let $X$ be a smooth quintic surface over a number field. We propose a proof that, after a finite extension, every simple constituent of either half-spin representation attached to the primitive second étale cohomology of $X$ with a Tate twist occurs in Tate-twisted cohomology of a smooth projective variety. On a complete curve, Hecke averaging cuts out the finite set of spin lifts of a dense orthogonal local system even when the system is nonrigid. A moving Hecke operation then recovers a half-spin factor. We transfer the realization to $X$ along two Lefschetz pencils, starting from the Fermat quintic.
\end{abstract}

\paragraph{Conventions.}
Let $X$ be a smooth quintic surface in $\PP^3$ over a number field $K$. Fix $p$ and use $\qp$ coefficients. Write $V_X=H^2_{\et,\mathrm{prim}}(X_{\bk})(1)$ with its cup form. Its rank is $52$, with labelled Hodge--Tate weights $(-1,0,1)$ of multiplicities $(4,44,4)$ in the convention that $\Q_p(-1)$ has weight $1$. We call an irreducible representation \emph{realized} if it is a subquotient of $H^i_{\et}(Y_{\bk})(j)$ for some smooth projective $Y/K$. Use the same word for a finite length module when each of its simple constituents is realized, without asserting that arbitrary extensions come from geometry.

\begin{thm}\label{main}
After finite extension making $V_X$ special orthogonal and admitting a continuous $\Spin_{52}$ lift, both half-spin representations of that lift are realized. The result holds for any such lift, and descends as a statement on constituents over any field of definition. In particular it applies to a rank-$2^{25}$ representation $W$ of weight four, arising from a $\mathrm{GSpin}_{52}$ lift of $V_X$ with Clifford norm $\Q_p(-4)$, up to finite order.
\end{thm}

\paragraph{Scope.}
Lemma~\ref{spectral} uses the de Rham geometric Langlands correspondence. Lemma~\ref{anchor} controls the arithmetic multiplicity space using a known fiber. The argument gives no bound on the dimension of the realizing variety and does not establish the general Fontaine--Mazur conjecture.
\clearpage
\section{The spectral input and its conventions}
Let $C/\C$ be a smooth connected projective curve of genus $h\ge2$. Set $G=\Spin_{52}(\C)$, $H=G^\vee=\mathrm{PSO}_{52}(\C)$, $Z=\Loc_G(C)$, the derived stack of de Rham local systems, and
\[
 \mathcal A=\mathrm{DMod}_{1/2}(\Bun_H(C)),\qquad
 \mathcal D=\mathrm{DMod}(C),\qquad \mathcal R=\QC(Z).
\]
All categorical tensors are derived. Use the half-twisted de Rham category of \cite[\S1.1]{GR} throughout. Fix a theta characteristic. Its trivialization of the determinant gerbe lets us test holonomicity and geometric origin in ordinary D-modules. The action remains the normalized one, as required by \cite[Remark 1.1.6]{GR}.

\paragraph{One moving point.}
For a finite-dimensional $G$-module $T$ write $\mathcal T\in\mathcal D\otimes\mathcal R$ for the universal local system and $\HH_T:\mathcal A\to\mathcal A\otimes\mathcal D$ for normalized moving Satake. For $D\in\mathcal D$ put $\lambda_D(N)=C^\bullet_{\DR}(C,D\otimes^!N)$. With $\ast$ denoting the spectral action, we use the identity
\[
  ({\rm id}\otimes\lambda_D)\HH_T(N)
       \simeq L_{T,D}\ast N,\qquad
  L_{T,D}=(\lambda_D\otimes{\rm id})\mathcal T.                  \tag{S}
\]
This is the singleton action of \cite[Theorem 1.2.4]{GR}. Its precise interpretation, including the shift for ordinary connections, is proved on page~\pageref{moving} using \cite{FR}. The action is on all of $\mathcal A$.

\paragraph{One eigensheaf.}
For a Zariski-dense $e$ there exists a nonzero holonomic object $F_e$ on which $L'\in\mathcal R$ acts by $e^*L'$. We use \cite[\S6.1, Theorem 6.1.3(1),(4)]{GR} with the unramified de Rham equivalence completed in \cite{GLV}. Density excludes reduction to a proper parabolic. The forgetful functor in that construction is induced by $e_*$, which is $\mathcal R$-linear for the fiber action on $\Vect$. This explains the asserted action. Only existence is needed. Compare \cite[Theorem 4.6.7.1]{F}.

There is a bundle $P$ with $P^! F_e\ne0$. Indeed, pass to a smooth chart and a smooth dense stratum of the support of a nonzero holonomic restriction. A closed point there detects it by exceptional pullback. Choose a trivialization at $P$ and write $\delta_P=P_!\C$. The map is schematic of finite type over each finite-type chart by the affine diagonal of the bundle stack. The holonomic !-pushforward is obtained there by duality, compatibly with smooth base change, and glues with its adjunction. Thus $\delta_P$ is locally holonomic of geometric origin and $\operatorname{RHom}(\delta_P,F_e)\ne0$.
\clearpage
\section{Isolating a finite set without rigidity}
Say a simple complex local system is of geometric origin if on a dense open it occurs in a smooth proper Gauss--Manin system. For simple factors we may use smooth projective families after shrinking, by projective modification, resolution and the degree or trace splitting over the generic fiber. This is the motivic notion of \cite[\S5.1]{F}. We pass between connections and local systems by regular Riemann--Hilbert.

\begin{lem}\label{spectral}
Suppose $E$ is an orthogonal rank-$52$ local system of geometric origin on $C$, with dense $\SO_{52}$ monodromy. If the monodromy lifts to $G$, both half-spin systems of any lift are of geometric origin.
\end{lem}
\begin{proof}
Write $B$ for the vector representation of $G$, and $\mathcal B$ for its universal local system. Form in $\QC(Z)$
\[
   L=R\Gamma_{\DR}(C,E^\vee\otimes\mathcal B),\qquad
   d=(2h-2)\,52^2,\qquad A=\Sym^{d+1}L .
\]
The connection differential is linear over the base, generally not over the curve. The two-term relative de Rham model is obtained by resolving the trivial left differential module by the Spencer resolution, with terms induced from $\OO_C$ and the tangent line. Its exactness follows from the symbol sequence, and the resolution pulls back over the test base. Filter the relative de Rham complex by form degree on each derived affine test base. Its two graded terms are vector bundles tensored with $\Omega_C^i[-i]$. Their proper smooth pushforwards are perfect and commute with derived base change. The same follows for $L$ by the filtration. It is placed in ordinary de Rham degrees. The derived symmetric power uses Koszul signs and is a retract of the ordered tensor power in characteristic zero.
At any complex point $a$ of $Z$, set $B_a=a^*\mathcal B$. If $B_a\not\simeq E$, then both $\Hom(E,B_a)$ and $\Hom(B_a,E)$ vanish. A nonzero map in either direction would be an isomorphism by simplicity of $E$ and equality of ranks. This includes nonsemisimple $B_a$. Duality gives $H^2=0$ as well as $H^0=0$. Hence $a^*L$ consists of a $d$-dimensional space in degree one. Its $(d+1)$st derived symmetric power vanishes. If $B_a\simeq E$, then $H^0\ne0$, so $a^*A\ne0$ by splitting complexes over a field. Thus
\[
                 a^*A\ne0 \quad\Longleftrightarrow\quad B_a\simeq E . \tag{1}
\]
There are finitely many such isomorphism classes. The invariant form is unique up to scalar by Schur. Rescaling the intertwiner over $\C$ gives an isometry, leaving at most two orientations. For fixed orientation lifts differ by a character in $H^1(C,\mu_2)$. All these lifts are dense in $G$ since their closures surject by a finite isogeny to the connected group of the same dimension. Their automorphism groups are the finite center.
\clearpage
\paragraph{The support filtration.}
The tangent complex at a lift $a$ is $R\Gamma_{\DR}(C,\Ad a)[1]$ \cite[\S3.2]{G}. The adjoint invariants and their duals vanish. Thus the finitely many lifts lie in the classical smooth Deligne--Mumford locus. Derived Nakayama detects the support of $A$ on finite-type charts. Its intersection with the closed complement of this locus must be empty, since otherwise some chart would give a complex point there. On a quasi-compact étale scheme chart over this locus the pullback of each point map is étale of finite type over $\C$, hence a finite set of closed points. Here one uses the finite-type diagonal. These points exhaust the support on that chart since a nonempty locally closed complement would have a complex point. The support is closed also in $Z$, so each of the finitely many disjoint residual gerbes is closed there.

The coherent cohomology sheaves of $A$ are killed by powers of the ideal of the reduced support. This is checked on a finite cover of a quasi-compact neighborhood, and outside the support they vanish. By truncations and the ideal filtrations,
\[
          A\in\operatorname{Thick}_{\mathcal R}
                  \{a_*\C\mid B_a\simeq E\}.                    \tag{2}
\]
Indeed on $B\operatorname{Aut}(a)$ the pushforward from the point is the regular representation, containing every simple as a retract. No splitting of an infinitesimal neighborhood is used.
\paragraph{Nonvanishing.}
Choose the specified lift $e$ and the bundle $P$ from Section~1. Set $M=A\ast\delta_P$. It is nonzero, since dualizability gives
\[
 \operatorname{RHom}(M,F_e)\simeq
 \operatorname{RHom}(\delta_P,A^\vee\ast F_e)
 \simeq (e^*A)^\vee\otimes\operatorname{RHom}(\delta_P,F_e)\ne0.
\]
By (S), $M$ is a retract of $d+1$ ordered vector Hecke integrations starting at $\delta_P$, with the shifted coefficient from page~\pageref{moving}. Hence $M$ is locally bounded holonomic of geometric origin by the verification below. No algebraic projector is assumed.

\paragraph{Varying the last modification.}
Take $T$ to be either half-spin. Then $\HH_T(M)\ne0$. Indeed two ordered operations with this self-dual $T$, restricted by exceptional pullback to the diagonal, have $M\boxtimes\mathrm{1}_C$ as a retract by (S2) on page~\pageref{twomove}. If the first output vanished so would this retract. Pullback at a curve point recovers $M$. Choose a bundle $Q$ with
\[
               J=(Q\times{\rm id}_C)^!\HH_T(M)\ne0 .
\]
As for $P$, some closed point of a finite-type chart detects the nonzero holonomic complex. Its bundle coordinate suffices by functoriality of exceptional pullback.
\clearpage
\paragraph{The ordered construction.}
Both vector and half-spin weights are minuscule. Their normalized kernels are of geometric origin by Proposition~\ref{minuscule}. Only the finite-order argument on page~\pageref{diagonal} is needed. The coefficient $E^\vee$ is motivic on $C$: its irreducible connection is the middle extension of its restriction to the good open, hence a subquotient of an open direct image. Each Hecke projection to the bundle and moving point is representable and proper with smooth projective homogeneous fibers. Work backwards from any finite-type smooth chart of the target. After forming the product with the proper curve for an integration, pull back the bounded correspondence. Its map to the preceding bundle stack factors through a quasi-compact open because the source is quasi-compact. Repeat for the finite ordered list. This also works when points coincide, since each step is a new modification.

On such opens we have schematic quasi-compact operations and can apply \cite[Proposition 5.1.7.1]{F}, or check on smooth charts by base change. The initial delta condition uses isomorphisms of bundles, hence the affine diagonal. All operations preserve bounded holonomicity locally and geometric origin of the simple constituents. In particular $J$ is a bounded holonomic complex of geometric origin. This argument uses no single finite-type atlas of the entire bundle stack.

\paragraph{Identifying the output.}
Page~\pageref{twomove} proves the family identity for $K_a=a_*\C\ast\delta_P$,
\[
        \HH_T(K_a)\simeq K_a\mathbin{\otimes_{\rm ext}} T_a^! ,
\]
where $T_a^!$ is the local system in the unit normalization. Apply the exact functor $L'\mapsto(Q\times{\rm id})^!\HH_T(L'\ast\delta_P)$ to (2). On each generator the output is $(Q^!K_a)\otimes T_a^!$. Even if the vector complex is unbounded, this is in the localizing subcategory of $\mathcal D$ generated by the $T_a^!$.

Each $T_a^!$ and $J$ is compact in $\mathcal D$, by bounded coherence on a smooth finite-type scheme. Consequently $J$ belongs to the \emph{thick} subcategory generated by those local systems. Indeed the ind-completion of their idempotent-complete thick span maps fully faithfully into $\mathcal D$ by compactness, with image the localizing span. Its compact objects are precisely that thick span. The long exact cohomology sequences for finite cones and closure under summands now show that every simple factor of $J$ is among the $T_a$, which are simple by density.

Thus some $T_a$ is of geometric origin. Quadratic twists come from finite étale covers. Reversing orientation exchanges the half-spins, and Clifford multiplication realizes the opposite one as a summand of the vector tensor the first. This proves the lemma.
\end{proof}
\clearpage
\section{Arithmetic transfer from one fiber}\label{transsec}
Fix an embedding $F\hookrightarrow\C$. For a lisse $\qp$-sheaf, restrict the geometric representation to the discrete topological fundamental group before applying a field isomorphism $\iota:\qp\simeq\C$. Write $\mathcal R_F$ for finite-dimensional continuous $G_F$-representations whose simple constituents are realized in the sense of page~1. This class is closed under subquotients and extensions by definition, under duals by Poincaré duality and under tensors by exactness and Künneth. It contains Tate and Artin representations. No splitting of arithmetic extensions is implicit.

For a finite extension $F'/F$, membership is equivalent to membership after restriction. In one direction use base change and exactness. In the other use the injection into induction of restriction. Induction is exact and takes realizing cohomology to the cohomology of the same smooth projective scheme viewed over $F$, by the decomposition over the embeddings of $F'$. A simple constituent of a finite direct sum occurs in one summand. If geometric connectedness is required, first choose a geometric component after finite extension and then use Weil restriction. In positive degree the sum of the one-factor terms in the product cohomology is the induced cohomology. In degree zero first take a product with $\PP^1$ and shift degree and twist.

\begin{lem}[Arithmetic transfer]\label{anchor}
Let $C/F$ be a smooth projective geometrically connected curve over a number field. Let $\Spp$ be a lisse $\qp$-sheaf on $C$ with absolutely irreducible geometric restriction. Suppose its associated complex local system on $C(\C)$ is of geometric origin. If $\Spp_a\in\mathcal R_{F(a)}$ at one closed point $a$, then $\Spp_x\in\mathcal R_{F(x)}$ at every closed point $x$.

In fact, under these assumptions there is a projective morphism $g:W\to C$ over $F$, smooth over a dense open, with $W$ smooth projective over $F$ (possibly disconnected), and integers $n,j_0$, such that $\Spp$ is a subquotient of $R^ng_*\qp(j_0)$ on \emph{all} of $C$ in the category of ordinary constructible sheaves.
\end{lem}

\begin{proof}
We first allow finite extension of $F$, keeping its name, and take $a$ rational. For a Galois representation $N$, write $\underline N$ for its pullback from the field. We will exhibit a single nonzero $G_F$-module $M$ such that $\Spp\otimes\underline M$ is a subquotient of a projective direct image on $C$. The fiber hypothesis will be used only to remove this constant factor. Projectivity of the total space will not require smoothness of every fiber.
\clearpage
\paragraph{Spreading out with moving punctures.}\label{spread}
Write $S_B$ for the complex local system in the hypothesis. On a dense open of $C_\C$ choose a smooth projective family in whose degree $i$ cohomology $S_B$ occurs, as in Section~2. We can take pure relative dimension $d$ by choosing a dimension stratum. By Deligne \cite[Proposition 4.2.5 and Theorem 4.2.6]{Del}, the rational Betti representation of this family is semisimple, also after extension of scalars to $\C$. Indeed over characteristic zero the semisimple finite-dimensional image algebra of the group algebra stays semisimple under scalar extension. Simplicity of $S_B$ follows by density of topological monodromy in the profinite image before changing coefficients. Thus the constituent embeds. We need no chosen algebraic projector.

Work inside $\C$ with $\overline\Q$ containing $F$. Choose a finitely generated $\overline\Q$-subalgebra of $\C$ carrying the equations of the family, its projective embedding and the coordinates of all the finitely many deleted points. Localize at nonzero elements. We obtain a smooth integral parameter variety $T/\overline\Q$ and a smooth projective family over
\[
             (C_{\overline\Q}\times T)-\bigcup_\nu\Gamma_\nu ,
\]
where the $\Gamma_\nu$ are disjoint sections. Indeed the points spread to sections after shrinking, and we remove their collision loci. Finite presentation spreads the closed embedding and the morphism. The nonsmooth locus has constructible image in $T$ missing the generic point, so its closure can be removed. The given complex point $t_0$ comes from the inclusion of the algebra into $\C$, hence survives every such shrinking.

Choose $t_1\in T(\overline\Q)$ and a piecewise smooth path from $t_0$ to $t_1$ in the connected manifold $T(\C)$. Along the path the distinct marked points move by an ambient isotopy $h_s$ of $C(\C)$ starting at the identity. For instance extend their velocities locally in time by vector fields supported in disjoint disks and integrate on the compact curve. On the resulting product of the initial punctured curve with the path interval, compare two local systems. One is the cohomology of the family, locally constant by smooth properness. The other is pulled back from $S_B$ on the fixed complete curve. The initial inclusion transports between these two systems since the initial slice is a homotopy equivalence. At the endpoint undo $h_1$. This recovers the restriction of the \emph{same} $S_B$, even when the punctures have braided. Compare the fixed-base argument of Litt \cite[Proposition 3.1.7]{Litt}.

The endpoint data descend to a number field. After enlarging $F$, write $j:U\hookrightarrow C$ for the resulting open, $f:Y\to U$ for the family and $\mathcal H=R^if_*\qp$. Neither the complex inclusion nor the isotopy has been asserted to descend.
\clearpage
\paragraph{The geometric inclusion and its Galois action.}
Choose compatible geometric base points, suppressing them from notation. Write $\Pi=\pi_1^{\et}(U)$, $\Pi_0=\pi_1^{\et}(U_{\overline F})$ and $S,H$ for the representations of $\Spp|_U,\mathcal H$. The group $\Pi_0$ surjects onto $\pi_1^{\et}(C_{\overline F})$, since a connected finite étale cover of the smooth curve stays connected over the dense open. Thus $S$ is still absolutely simple over $\Pi_0$. The topological group $\pi_1(U(\C))$ has dense image in $\Pi_0$ by comparison and invariance under algebraically closed field extension. By smooth proper comparison its representation on $H$ is obtained from the rational Betti matrices by scalar extension. Apply $\iota^{-1}$ to the entries of the intertwining inclusion at the endpoint. The resulting matrix over $\qp$ intertwines the dense group, hence $\Pi_0$ by continuity of both original étale representations. This never applies $\iota$ to a limit.

Set
\[
 M=\Hom_{\Pi_0}(S,H)\ne0,\qquad
 S\otimes M\longrightarrow H,\qquad v\otimes u\longmapsto u(v).
                                                               \tag{3}
\]
Normality makes $M$ stable under $g\cdot u=H(g)uS(g)^{-1}$. This continuous action kills $\Pi_0$ and so factors through $G_F$. Evaluation is $\Pi$-equivariant. A nonzero kernel would contain a simple $\Pi_0$-submodule isomorphic to $S$, as the source is a sum of copies of $S$ geometrically. By Schur's lemma its inclusion would have the form $v\mapsto v\otimes u$ with $u\ne0$, impossible since evaluation then gives $u$. Thus (3) is injective. Individual nonzero elements of $M$ need not be arithmetic intertwiners. A nonsplit unipotent action on two copies can leave only one independent intertwiner fixed. Geometric simplicity matters too. If $S$ is two trivial copies and $H$ one, the evaluation map has rank one on a four-dimensional source.

\paragraph{Compactifying the auxiliary family.}
Take the closure in a projective space over $C$ using the chosen embedding, with only components dominating $C$. Apply resolution of the pair in characteristic zero, preserving $Y$ over $U$. We obtain a projective map $\bar f:\bar Y\to C$ with smooth projective total space and simple normal crossings reduced boundary after finite extension. Each component is flat over the curve by torsion-freeness over its local discrete valuation rings. Multiplicities in the special fibers are allowed. Further field extension restricts the arithmetic action on $M$ and leaves (3) intact.
\clearpage
\paragraph{The specialization map over the ground field.}
In ordinary étale sheaves let $\mathcal B=R^i\bar f_*\qp$. The restriction map
\[
                  \mathcal B\longrightarrow j_*\mathcal H          \tag{3a}
\]
is defined over $F$. It is the identity on $U$. For a closed point $t\notin U$ use the strict henselization of the curve at a geometric point above $t$. Denote the inertia group of its punctured trait by $I_t$ and the special fiber by $D_t$. Proper base change and the stalk description of $j_*$ identify (3a) there with
\[
 H^i_{\et}(D_{t,\overline{F(t)}},\qp)\longrightarrow H^{I_t}.
\]
This is the natural specialization map, from cohomology over the strict trait to sections over its generic point. It is $G_{F(t)}$-equivariant because (3a) is a sheaf map over $F$. Equivalently the decomposition group acts on the target through its residue quotient. No arithmetic splitting of the decomposition group is required.

The strict trait is excellent of equal characteristic zero (the curve is of finite type over a field) and $p$ is invertible there. The total space remains regular under localization and strict henselization. Flatness and projectivity persist by base change. The local invariant cycle map is the map in \cite[\S3.1, (3.2)]{EW}, applied componentwise. To see surjectivity with rational coefficients, embed in $\C$. The same natural map is restriction to local invariants on the punctured disk in the complex local invariant cycle theorem \cite[Theorem 54]{BC}, by comparison of constructible direct images. The local topological loop generates a dense subgroup of geometric inertia. This proves surjectivity after forgetting the Galois action. Thus (3a) is an epimorphism, as its constructible cokernel vanishes at all geometric closed points.

Write $\mathcal A_0=\Spp\otimes\underline M$. Since $\mathcal A_0$ extends lisse, $\mathcal A_0\simeq j_*j^*\mathcal A_0$ by the same stalk description. Left exactness of $j_*$ applied to (3) gives
\[
                    \mathcal A_0\hookrightarrow j_*\mathcal H
                                   \longleftarrow\mathcal B
\]
with the right arrow surjective. The preimage of $\mathcal A_0$ in $\mathcal B$ therefore surjects onto it on the entire curve. The injection is essential. For a single unipotent Jordan block of size two the invariants map to zero in the trivial one-dimensional quotient.

For every closed $t$, $\mathcal B_{\bar t}$ belongs to $\mathcal R_{F(t)}$. At a bad fiber, discard nilpotents, split the components after finite extension, and use the alternating resolution by their intersections. Its exactness on stalks is the augmented simplex calculation. The intersections are smooth projective, so the resulting finite cohomology filtration gives the claim by descent.
\clearpage
\paragraph{Cancellation with one simple submodule.}
Choose a nonzero $G_F$-submodule $N\subset M$ of minimal positive dimension, hence simple. Exactness of stalks shows $\Spp_a\otimes N\in\mathcal R_F$ even if $a\notin U$. Since $\Spp_a\in\mathcal R_F$, the injection
\[
 N\longrightarrow \Spp_a^\vee\otimes\Spp_a\otimes N,\qquad
 n\longmapsto {\rm id}_{\Spp_a}\otimes n
\]
shows that $N$ and $N^\vee$ are realized. Likewise at every closed point $x$ use
$\Spp_x\hookrightarrow(\Spp_x\otimes N)\otimes N^\vee$ after restriction to the residue field, via $\mathrm{id}_N$. Restriction and induction return the assertion over the original residue field. In fact for any pair $x,a$ over a common finite extension, even without the hypothesis on $\Spp_a$, the same identity exhibits $\Spp_x\otimes\Spp_a^\vee$ as a subquotient of $\mathcal B_{\bar x}\otimes\mathcal B_{\bar a}^\vee$. Tensor this inclusion on subquotients by $\Spp_a$ and insert $\mathrm{id}_{\Spp_a}$ to obtain (4) below.

\paragraph{A single relative realization.}
As $N^\vee$ is simple, choose a smooth projective $Z/F$ such that $N^\vee$ is a subquotient of $H^k_{\et}(Z_{\overline F},\qp)(j_0)$. Constant pullback is exact. Since $\Spp\otimes\underline N$ is a subquotient of $\mathcal B$, tensoring and inserting $\mathrm{id}_N$ realize $\Spp$ as a subquotient of
\[
          \mathcal B\otimes\underline{H^k_{\et}(Z_{\overline F},\qp)}(j_0).
\]
The sum of the external product maps over all bidegrees of total degree $i+k$ is an isomorphism by proper base change and Künneth on every stalk. Hence this tensor is a summand of $R^{i+k}g_*\qp(j_0)$ for $g:\bar Y\times_F Z\to C$ via $\bar f$. This includes the singular fibers. No arithmetic splitting of (3) or of the realizing subquotient was used.

Finally restore the initial notation, with $F'/F$ the accumulated finite extension and $h:C_{F'}\to C$. The unit $\Spp\to h_*h^*\Spp$ is injective on stalks. Finite étale direct image is exact, so composing the constructed map with $h$ proves the stronger claim over $F$. The total space stays smooth projective over $F$, and removing the images of the finitely many bad points gives a smooth family.
\end{proof}

The conclusion concerns a subquotient in ordinary sheaves. Its restriction to the dense smooth locus gives a realization at the generic point as well. In particular it does not supply an algebraic projector, a smooth family on the whole curve, or realizations of arbitrary extensions in $\mathcal R_F$.
\clearpage
\paragraph{Two variables without a known fiber.}
There is also a check which explains exactly what the one-fiber assumption supplies. With the geometric-origin and simplicity hypotheses alone, put
\[
    \mathcal P=p_1^*\Spp\otimes p_2^*\Spp^\vee\quad\text{on }C\times_F C.
\]
Here $p_1,p_2$ are the projections. Then $\mathcal P$ is itself a subquotient of a projective direct image with a Tate twist and smooth projective total space over $F$.

Indeed work first over the enlarged field of (3). Geometric semisimplicity of $H$ follows from Betti semisimplicity by comparison and density. The image of (3) is the entire $S$-isotypic part for $\Pi_0$. Its complement, the sum of the other geometric isotypic parts, is $\Pi$-stable. To see this, conjugation permutes the types and fixes the type of $S$ because $S$ extends to $\Pi$. Hence there is also an injection
\[
                 S^\vee\otimes M^\vee\hookrightarrow H^\vee.
\]
Use Poincaré duality $H^\vee=H^{2d-i}_{\et}(Y_{\bar\eta},\qp)(d)$, with $\bar\eta$ a geometric generic point. Apply (3a) separately in degrees $i$ and $2d-i$. This gives subquotients on $C$ for the two factors even at the boundary. We never identify the dual of inertia invariants with invariants of the dual.

External product is exact in each variable. Both copies of $M$, one dualized, now come from the \emph{same} Galois group through the structure map of $C\times_F C$. Inserting $\mathrm{id}_M$ and applying Künneth exhibits $\mathcal P$ as a subquotient of the single sheaf
\[
          R^{2d}(\bar f\times\bar f)_*\qp(d).
\]
Finite étale pushforward on the product descends this conclusion as before. Restricting to a pair of points gives the tensor of their fibers with the second dualized. This argument does not give a single fiber without additional information. A twist of $\Spp$ by an arithmetic character cancels from $\mathcal P$. For example, over a field on which the cyclotomic character lands in $1+p^2\Z_p$ (in $1+8\Z_2$ at two), its square root exists by logarithm and exponential. As a constant arithmetic line it has trivial geometric restriction. Its fibers cannot be realized since twice an integral Hodge--Tate weight cannot be the cyclotomic weight.

\paragraph{Priority of the transfer.}
Litt \cite[Proposition 3.1.7]{Litt} spreads a family on a fixed base to prove arithmeticity. Liu--Zhu \cite[Theorem 1.1 and Remark 1.1]{LZ} propagate de Rhamness and finite ramification and formulate a relative conjecture. Kerz's argument in Petrov \cite[Lemma 6.2]{Pet} uses the same external tensor to deduce geometric origin from a conjectural arithmetic realization. Here geometric origin is assumed. We use the common multiplicity space to recover arithmetic subquotients, and a realized fiber to recover the single sheaf. We found no exact antecedent for the whole-curve formulation among these sources. No priority is claimed for the tensor construction or the standard inputs.
\clearpage
\section{Linking two surfaces by a pencil}
Fix $u$ in the open set $\mathcal U=\PP^{55}-\Delta$ of quintic surfaces. The incidence of a form singular at a marked point is a projective bundle of dimension $55-4+3=54$. Two distinct marked singularities give dimension $55-8+6=53$. Move them to coordinate vertices and use the disjoint monomials $x_i^5,x_i^4x_j$ for the two first jets. At one vertex the monomials $x_i^3x_jx_k$ with $j,k\ne i$ prescribe the quadratic part independently. Degeneracy cuts the incidence by one. Thus the reduced discriminant is an irreducible hypersurface whose general point has just one ordinary node. There the critical point equations have invertible Hessian, leaving the critical value as local equation with nonzero differential given by evaluation.

Projection of $\Delta$ from $u$ is finite (proper with finite fibers) and generically étale. Omit the branch locus and the images of the closures of the exceptional sets above. The remaining directions form a nonempty open $D$ in $\PP^{54}$. Each such line has only simple nodal crossings.

\paragraph{Surjectivity for every direction in $D$.}
Blow up $u$, restrict to $D$ and delete the inverse image of $\Delta$. The punctured-line bundle is locally topologically trivial by local labelling and isotopy of the distinct punctures. Its exceptional section blows down to $u$. Off the section blowdown identifies the space with a dense open of $\mathcal U$. This open surjects on fundamental groups by transversality to a smooth stratification of its complement. Change base point along a path to the section. The exact sequence of the bundle says that the fiber group and section group generate the total group. The section group dies under blowdown. Thus each punctured line surjects on $\pi_1(\mathcal U,u)$.

Beauville \cite[Théorème 2]{Beau} gives finite index in the integral isometries fixing the hyperplane class. Their restriction is arithmetic on its primitive orthogonal. Indeed the kernel of the action on the finite discriminant group of the primitive lattice extends by identity on the hyperplane, preserving the overlattice. The signature is $(8,44)$ by Hodge index. Borel density gives connected Zariski closure $\SO_{52}$, also for geometric étale monodromy by comparison.

\paragraph{Two lines and their completions.}
For the Fermat point $a$ and the prescribed $u$, the two opens of possible second points meet in a dense open of $\mathcal U$. Choose $y$ there over a finite extension. On $ay$ and $yu$ there are $4\cdot4^3=256$ punctures each. Indeed the first-jet incidence on $\PP^3\times\PP^1$ has degree $\int_{\PP^3}c_3(J^1\OO(5))=256$ by the jet and Euler sequences, with simple zeros by transversality. Picard--Lefschetz gives reflections on primitive cohomology. The double cover defined by a binary discriminant equation of degree $256$ is geometrically connected, with smooth completion $C_0$ of genus $127$. Its character agrees geometrically with determinant since meridians generate and both take value $-1$ there. Upstairs inertia acts by reflection squares. The arithmetic sheaf extends since the kernel for filling in punctures is normally generated by these geometric inertia groups. The remaining determinant factors through the number field and dies after finite extension. Finite-index restriction preserves connected monodromy.
\clearpage
\section{A lift on the curve and the Fermat fiber}
Work over a finite $p$-adic coefficient field splitting the form. The differential of $\Spin_{52}\to\SO_{52}$ is invertible, including at $p=2$ in characteristic zero. Choose a compact open subgroup inside an analytic inverse chart, disjoint from the nonidentity kernel element. Its image is an open subgroup $J$ and the inverse there is a continuous homomorphism. This makes no assertion of surjectivity on all local points.

Pull $J$ back under the \emph{arithmetic} representation of $\pi_1(C_0)$. This open subgroup defines a finite étale cover with a spin lift. Enlarge the number field and take a geometrically connected component $C$. It maps onto $C_0$ and its geometric group has finite-index image there. The projected geometric image is still dense in $\SO_{52}$. Its lifted closure has full dimension by finiteness of the isogeny, hence equals the connected spin group. The two half-spin sheaves $\Spp^\pm$ are therefore geometrically absolutely simple.

On the good open the primitive sheaf is a summand of surface cohomology after twist. Comparison in Betti bases identifies its discrete topological monodromy with the rational one. The open surjects on the fundamental group of the complete curve, and the meridian squares are already trivial in Betti cohomology. Applying $\iota$ of Section~\ref{transsec} to matrices of the discrete group gives a complex lift, up to change of isometry. Density passes first to the discrete group by profinite density and continuity, then through $\iota$ by polynomial equations. No topological continuity of $\iota$ is needed. Lemma~\ref{spectral} now gives geometric origin for both half-spins.

\paragraph{The Fermat decomposition.}
At $a$, include $\mu_5$ in the number field and coefficient field. The diagonal group $(\mu_5)^4/\mu_5$ acts over the base. Its distinct primitive eigenlines are indexed by
\[
 b_i\in\{1,2,3,4\},\quad \sum b_i=5k,\qquad
  H^{3-k,k-1}_{\rm prim}\ \text{before the Tate twist}.
\]
Indeed the Griffiths residue \cite{Gr} with monomial $\prod x_i^{b_i-1}$ has pole order $k$. The volume form contributes the extra one in each exponent. The Jacobian ring basis, semisimplicity of the finite group and comparison give the assertion, with dimensions $4,44,4$. Opposite indices pair perfectly in the twisted space. Distinct diagonal indices need not give distinct Galois characters.

Up to permutation, the indices are
\[
 1112,\ 3444,\ 1333,\ 2224,\qquad 1144,\ 1234,\ 2233 .
\]
The first four orbits have size four each. Coordinate permutations are defined over the base, so the corresponding Galois characters are constant within each orbit. In the order displayed they are $A,A^{-1},B,B^{-1}$ by duality. The remaining $6+24+6=36$ lines are trivial as Galois modules after the indicated twist. We verify this directly.
\clearpage
\paragraph{The algebraic lines.}
Each remaining index permutes to $(i,-i,j,-j)$ modulo five with $ij\ne0$ in $\F_5$. For $\zeta$ a primitive fifth root put
\[
 L_{st}:\quad x_0=-\zeta^s x_1,\qquad x_2=-\zeta^t x_3
 \quad (s,t\in\F_5).
\]
Their classes in $H^2(1)$ are Galois fixed. The intersection matrix has diagonal $-3$ by adjunction, entry one when exactly one index agrees (distinct tangent lines at the intersection), and zero otherwise. On the vector with entries $\zeta^{is+jt}$ it has eigenvalue $-3-1-1=-5$. The resulting Fourier sum of classes is nonzero, primitive by the zero coefficient sum, and transforms by the desired diagonal character up to simultaneous inversion, by translation of the indices. Both signs occur. Permute the coordinates to finish. This is the classical Fermat line calculation, cf.\ \cite[Theorem 3.1 and \S6.2]{Lines}.

\paragraph{One sign character for both half-spins.}
Use hyperbolic pairs of opposite eigenlines. The resulting torus coordinates of the vector image are four copies of $A$, four of $B$ and eighteen of $1$. The preimage of this ambient maximal torus is a maximal torus: a maximal torus above it maps onto it and contains the full central kernel. Its weight lines thus restrict to actual continuous Galois characters. An orientation choice may exchange the two modules.

Let $\xi_0$ be the restriction of the all-plus half-weight. Its square is $A^4B^4$, so $\epsilon=\xi_0 A^{-2}B^{-2}$ has order dividing two. Flipping signs subtracts the corresponding vector weights in the character lattice. Hence every weight in either parity restricts to
\[
             \epsilon A^{2-i}B^{2-j},\qquad 0\le i,j\le4 ,
\]
where $i,j$ count flips in the two blocks. For each parity its multiplicity as a sign count is $2^{17}\binom4i\binom4j$, before merging equal characters. Thus both fibers are realized by tensor powers of Fermat cohomology, duals and an Artin factor. We never take a square root of an arbitrary geometric character or assume that local algebraicity passes to such roots.

\paragraph{Finishing Theorem~\ref{main}.}
Take a common finite extension with points above $a,y$ on the first component and $y,u$ on the second. Apply Lemma~\ref{anchor} to both half-spins on the first. At $y$ the two vector fibers identify isometrically with $V_y$ by base change. An orientation-preserving change of frame lifts over $\qp$ and after conjugation the ratio of the lifts is a continuous character into the central $\mu_2$. A reflection changes orientation and exchanges the half-spins by Clifford conjugation. Both are available and Artin twists preserve realization. Apply Lemma~\ref{anchor} on the second curve, compare with any prescribed lift at $u$ in the same way, and descend by Section~\ref{transsec}. For $\mathrm{GSpin}$ first kill the finite norm error. Multiplying by $\Q_p(2)$ cancels $\Q_p(-4)$ since norm squares scalars. Undo the twist on $W$, where scalars act with exponent one.
\clearpage
\section{A prescription for the witness and failure tests}
\paragraph{Cohomology groups to use.}
For either pencil fix $P,Q$ as on page~4. Use the ordered modifications on page~5, without a spectral projector as algebraic input. The pulled-back complex before taking the retract has a simple constituent among the half-spin twists. The definition and stability results in \cite[\S5]{F} give a smooth projective family over an open for such a constituent. Tensoring by a finite cover and, if necessary, the original quintic family repairs the character and orientation. Spread the resulting family out as in Section~\ref{transsec} and denote by $B_t$ its smooth fiber cohomology in degree $i$, or the cohomology in degree $i$ of the resolved model's possibly reducible special fiber when $t$ is omitted. With $s$ the starting point, $t$ the endpoint, a container for the desired constituent is
\[
                        B_t\otimes B_s^\vee\otimes \Spp_s.           \tag{4}
\]
More precisely all its required simple factors occur there. Indeed $\Spp_t\otimes M$ is a subquotient of $B_t$, and $M^\vee$ is a subquotient of $B_s^\vee\otimes\Spp_s$. Use the identity in $M\otimes M^\vee$. In (4) replace singular fibers by the disjoint list of smooth projective strata intersections in their cohomological descent sequence, taking all relevant degrees. Replace duals by Poincaré duals and twists. For the second pencil substitute the first expression for the starting fiber, including a possible quadratic twist. At the Fermat end use powers of the Fermat surface and Artin schemes. Finally use products, select an occurring factor and induce to the desired field. This prescription is existential at the choices $P,Q$ and the auxiliary family. It gives no effective degree bound.

\paragraph{Checks for a full-monodromy fiber.}
For a normalized spin lift the signed half-sums of the torus coordinates $(1,1,1,1,0^{22})$ range from $-2$ to $2$. The unused signs have $2^{21}$ choices in either parity. Untwisting gives
\[
           (\dim W_j)_{j=0}^4=2^{21}(1,4,6,4,1).
\]
At a dense fiber the marked element $-1$ in the kernel of the vector action acts as minus the identity. A construction based solely on mixed tensors of the vector representation would fail this test. Here the final Hecke modification uses a half-spin weight itself. Its availability follows from using $H$ dual to the simply connected spin group. Replacing the spectral group by $\SO_{52}$ would lose precisely this step.

\clearpage
\section{Checks on the argument}
\paragraph{Nonrigidity.}
The tangent dimension at a dense lift is $(2h-2)\cdot1326>0$. Applying a rigid-local-system theorem directly would be invalid. The symmetric-power operation is on the \emph{derived} complex, with its degrees fixed before symmetrizing. With ordinary symmetric powers of the middle vector space the generic term survives. Already on the genus-$127$ curve the required power is $681409$, increasing with the degree of the étale cover. It need never be expanded. No compactness statement for the entire automorphic stack is required.

\paragraph{Adversarial tests for the spectral argument.}
First, fixed-point eigenvalues alone cannot recover a moving local system. Even distinct rank-one flat bundles have isomorphic vector spaces at each closed point. The functorial calculation on page~\pageref{moving} uses all test D-modules. Second, equality of ranks is essential in (1). Appending a trivial summand to $E$ gives a nonisomorphic system still receiving a nonzero map. Third, an object supported at a single closed point need not split into skyscrapers, as the module $\C[t]/t^2$ illustrates. The proof uses only a filtration.

Fourth, replacing $a_*\C$ by the trivial character of the residual gerbe in the eigenidentity is unsafe. Already on $B\mu_2$, tensoring the trivial character by the sign changes it. The full regular representation has the required projection formula. Fifth, ignoring the twisting convention is particularly dangerous for the spin modifications, whose orbit dimensions are odd. Section~\ref{satsec} checks the possible line factors. The most specialized external input is the normalized de Rham spectral action and eigensheaf existence. This audit takes those results as inputs.
\paragraph{Geometric and arithmetic checks.}
The argument does not identify an abstract complex fiber with an arithmetic one. The known fiber removes the constant factor in (3). Twisting a constant geometric sheaf by an unknown arithmetic character shows the defect in a descent ignoring $M$. The omitted-fiber argument uses a specialization surjection onto inertia invariants of the \emph{ambient} family. No exactness of inertia invariants on quotients is invoked. The use of $p$-adic analytic local sections occurs only after open restriction. The Fermat calculation constructs a common quadratic discrepancy. Mere existence of a square root would be insufficient, as the cyclotomic example on page~11 shows.

\paragraph{Remaining scope.}
This method starts with a known geometric vector local system in a family with large connected monodromy, finite boundary monodromy, and a fiber whose lifts are realized. There is no construction here placing every abstract geometric Galois representation in such a family. Even accepting the theorem of this manuscript leaves that question open. We seek only a Galois subquotient. We never claim an algebraic Kuga--Satake correspondence, a cycle projector or a motive in a category requiring such a projector.

\clearpage
\section{Compatibility in the moving variable}\label{moving}
\paragraph{The two actions on a singleton.}
Use the half-twisted action of \cite[\S\S1.1--1.2, Theorem 1.2.4]{GR}. Precompose the equivalence of action functors there with the singleton functor from $\operatorname{Rep}(G)\otimes\mathcal D$ to the Ran category. Keep $T$ fixed and let $D$ vary over \emph{all} of $\mathcal D$. The automorphic construction takes the normalized Satake kernel of $T$ with base unit, inserts $D$ by !-tensor from the moving point, and integrates. The projection formula moves that insertion to the curve coordinate of the output. Thus its value on $N$ is $({\rm id}\otimes\lambda_D)\HH_T(N)$. The bundle gerbes are unchanged. This uses singleton linearity, not a monoidal identification of an untwisted Hecke action.

Spectral localization evaluates on $C_{\DR}\times Z$ and integrates the curve variable \cite[(4.1)--(4.2)]{G}. Its value is $(\lambda_D\otimes{\rm id})\mathcal T$, functorially in $D$, exactly as in \cite[proof of Lemma 3.3.2.1, p.~10, n.~3]{FR} or the longer version, proof of Lemma 4.2.3.1, pp.~20--21, n.~18. We use that computation on the spectral side. The half-twisted action theorem gives the natural equivalence (S) on the entire automorphic category.

\paragraph{Transposition before taking any fiber.}
Write $\alpha_N:\mathcal R\to\mathcal A$ for $L'\mapsto L'\ast N$. Write $\tau$ for interchange of tensor factors. There is a natural equivalence
\[
        \HH_T(N)\simeq \tau({\rm id}_{\mathcal D}\otimes\alpha_N)(\mathcal T).
                                                                    \tag{S1}
\]
Indeed the curve category is dualizable. Its Verdier pairing on presentable categories is $(D,D')\mapsto\lambda_D(D')$. Hence $\mathcal A\otimes\mathcal D$ identifies with continuous functors $\mathcal D\to\mathcal A$ by this pairing. The image of the right side is $D\mapsto\alpha_N((\lambda_D\otimes{\rm id})\mathcal T)$ by interchange of continuous functors. Equation (S) identifies the functors, including their maps on morphisms. No duality on the bundle stack or self-duality of $\QC(Z)$ enters. Checking only delta modules at closed points would not give this conclusion.

\paragraph{Normalization.}
Write $V^!$ for the unit-normalized crystal of a flat bundle. On our curve this corresponds to the ordinary local system shifted by $[2]$. Thus $V^!\otimes^!W^!=(V\otimes W)^!$ and integration gives ordinary cohomology shifted by $[2]$. Equivalently the right de Rham complex of the dualizing D-module has its two terms in degrees $-2,-1$. Taking $D=(E^\vee)^![-2]$ gives exactly $L_{B,D}=L$, also in families by the relative de Rham complex on page~3. The symmetrizer is on this complex, without using any commutativity constraint on geometric modifications.
\clearpage
\paragraph{Two consequences of (S1).}\label{twomove}
First let $a$ be a lift from (1), take $D_0\in\mathcal A$ and put $K_a=a_*\C\ast D_0$. The point map factors through its closed residual gerbe, with finite stabilizer, and is finite. For every $L'\in\mathcal R$ the projection formula gives a natural equivalence
\[
  \alpha_{K_a}(L')\simeq (L'\otimes a_*\C)\ast D_0
       \simeq a^*L'\otimes K_a .
\]
Here $a^*L'$ is a complex of vector spaces. In particular applying (S1) gives $\HH_T(K_a)\simeq K_a\otimes_{\rm ext}T_a^!$. This works because $a_*\C$ carries the regular representation on the residual gerbe. Projection to its invariant line before this step would invalidate the formula.

Second, for two ordered operations keep both curve coordinates, with no intervening integration. Write $\Delta:C\to C^2$ for the diagonal. Then
\[
 ({\rm id}\otimes\Delta^!)(\HH_{T'}\otimes{\rm id}_{\mathcal D})\HH_T(N)
                 \simeq\HH_{T'\otimes T}(N).                      \tag{S2}
\]
To see this, take the external product of the two universal systems, multiply the two spectral factors in $\mathcal R$, and apply $\alpha_N$ on the result. This gives the two-operation object by (S1) and associativity of the action. More explicitly, on pure tensors $D'\otimes L'$ and $D\otimes L$ the two descriptions give
\[
   (L'\ast(L\ast N))\boxtimes D'\boxtimes D,\qquad
   ((L'\otimes L)\ast N)\boxtimes D'\boxtimes D .
\]
The comparison is natural and extends by separate continuity, since pure tensors generate the tensor product of these presentable categories. Applying $\Delta^!$ on the curve coordinates is !-tensor. Evaluation of representations on the universal torsor is tensorial in precisely this normalization. This proves (S2) as an equality up to natural equivalence on the entire diagonal. There is no extension from the disjoint locus and no assertion that a fusion comparison is an isomorphism by its fibers.

\paragraph{The unit on the diagonal.}
For $T$ irreducible self-dual, split the trivial representation off $T\otimes T$ by the identity and normalized trace after identifying one copy with $T^\vee$. Functoriality in (S2) makes $N\boxtimes\mathrm{1}_C$ a retract of the left side, where $\mathrm{1}_C$ is the !-unit. Indeed $\mathcal T$ for the trivial representation is $\mathrm{1}_C\boxtimes\OO_Z$. These are ordered operations, including for alternating self-duality. Neither arrow requires a sign choice in a symmetric or exterior square. This observation will prove the finite-order conclusion used in Lemma~\ref{spectral} independently of the inverse-modification calculation.

\paragraph{Higher tensor powers.}
The same argument with the small diagonal in $C^m$ works whenever $\mathbf 1$ is a summand of $T^{\otimes m}$. In particular a representation of a connected semisimple group has trivial determinant, so one can use $m=\dim T$ via antisymmetrization over $\C$. For a single kernel already known to have the form on page~\pageref{diagonal}, the argument there then produces $U^{-m}$ instead of $U^{-2}$. This observation gives finite order without self-duality. It does not prove the single-kernel description for other labels.
\clearpage
\section{The half-twist on the minuscule kernels}\label{satsec}
\begin{prop}\label{minuscule}
For the vector and both half-spin modules, the normalized one-point Satake kernels in Lemma~\ref{spectral} are of geometric origin after trivializing the bundle gerbes by a theta characteristic. On the local minuscule orbit, in the square root specified below, each is the shifted pullback of a finite-order line on $C$. The precise quadratic bound is proved separately on pages~\pageref{sharp}--\pageref{squareproof}.
\end{prop}
\begin{proof}
Write $\kappa^2=\omega_C$ for the chosen theta characteristic, with $\omega_C$ the canonical line. Use the simply connected spectral group $G$ and adjoint geometric group $H$ of page~2. Our input is the de Rham, half-twisted spherical category and its action on the affine Grassmannian in \cite[\S\S1.1, 1.5--1.7]{II}. In their notation the geometric group is called $G$. The categories are equivariant, so the auxiliary $\rho(\omega_C)$-twist is accounted for by the quotient identification in \cite[(1.3), \S1.5.8]{II}.

We use two specific facts. First, the functor $\mathrm{Sat}^{\rm nv}$ is monoidal over a single moving point with the relative convolution product. This follows by composing the monoidal functor $\mathrm{nv}$ of \cite[\S1.6.6]{II} with the inverse in Theorem 1.7.2, as in \S1.7.6 there. Use the constant representation with the !-tensor unit on the curve. Second, at a fixed point the image is the spherical intersection complex with label $-w_0\lambda$, by Example 1.7.4 there. In type $D_{26}$ an even number of sign changes is allowed, so $w_0=-1$. Each $\lambda$ here is self-dual and minuscule, hence its orbit is closed, smooth and carries a rank-one coefficient. We derive the assertion over the curve below, without identifying a family from its individual fibers.

\paragraph{Which gerbe.}
In the terminology of \cite[(9.1), \S6.3.4]{GL}, the additional gerbe is trivial and the half-determinant gerbe remains. Taking the additional gerbe itself to be the half-determinant would instead cancel the twist on the Grassmannian and change the source of Satake \cite[\S\S6.3.5, 9.2.2]{GL}. We never use that substitution. The Pfaffian has parity $\langle2\rho,\lambda\rangle$ modulo two \cite[Remark 1.1.4, n.~7]{II}. It is odd for both spinor orbits. All trivializations below concern individual spaces or ordered modifications. They do not identify the ordinary untwisted factorization structure with the twisted one.

\paragraph{Two failure tests.}
The argument below uses the triviality of the \emph{additional} gerbe. An arbitrary metaplectic level could change the permitted coweights. The two-copy test uses self-duality. For type $D_{25}$, negating all the signs of a half-spin weight changes their parity. In that case the unit lies in the product with the other half-spin. That test controls only the product of the two lines. The higher-power argument on page~\pageref{twomove} avoids this limitation.
\clearpage
\paragraph{The relative determinant in families.}\label{reldet}
Fix the original bundle on the disk and a modification at $x$. Write $\Lambda_0,\Lambda_1$ for the adjoint lattices in the common meromorphic bundle. Set $I=\Lambda_0\cap\Lambda_1$, $A_i=\Lambda_i/I$ and use the convention
\[
 D_{01}=\det A_1\otimes(\det A_0)^{-1}.
\]
This is the ratio of adjoint determinants of cohomology, modified over original. Indeed both bundles contain the same elementary modification with lattice $I$ and the cokernels are the $A_i$ on the graph. The inverse convention dualizes the determinant and its square root.

Use an invariant nondegenerate symmetric form. Its pairing of $A_0$ and $A_1$ modulo regular functions is well defined by integrality on each lattice. In a local coweight frame $\Lambda_1=\operatorname{Ad}(t^\lambda)\Lambda_0$, corresponding root lattices have exponents $0$ and $\langle\alpha,\lambda\rangle\in\{0,\pm1\}$. The $+1$ root in $A_0$ pairs with the $-1$ root in $A_1$ by the coefficient of $t^{-1}$. There is no toral quotient. On a moving graph $\Gamma$, the simple principal parts $\mathcal O(\Gamma)/\mathcal O$ are the normal line $T_C$ pulled back to the graph. In particular, replacing $t$ by $at+O(t^2)$ multiplies the principal-part basis by $a^{-1}$. The calculation in frames proves local freeness, formation under base change and the invariant perfect pairing, since such frames exist locally on the orbit. For $r=\dim H/P_\lambda$ we obtain
\[
 A_1\simeq A_0^\vee\otimes T_C,\qquad
 D_{01}\simeq(\det A_0)^{-2}\otimes T_C^{\otimes r},\qquad
 R_{01}=(\det A_0)^{-1}\otimes\kappa^{-r}.                         \tag{5}
\]
Pullbacks from $C$ are suppressed. This gives an equivariant object $R_{01}^2\simeq D_{01}$ of the root gerbe on the orbit. Changing $\kappa$ by a two-torsion line $B$ changes the displayed root by $B^{-r}$.

\paragraph{Independent check and priority.}
The tangent along the orbit is the original adjoint lattice modulo the intersection, namely $A_0$. Thus $(\det A_0)^{-1}$ is the relative canonical line. Formula (5) agrees with Beilinson--Drinfeld \cite[\S\S4.6.13--4.6.19, (241), (249)]{BD} and Etingof--Frenkel--Kazhdan \cite[Theorem 1.1, (1.2)--(1.3), \S5.4]{EFK}, with $q_2$ fixed and $q_1$ varying. Here $r=\langle2\rho,\lambda\rangle$ equals $50$ or $325$. The curve exponent is therefore $-25$ or $-325/2$. The half-integral exponent uses the double cover of the coordinate group. The direct lattice computation applies also over unstable bundles.

\paragraph{Parity check.}
For the vector weight the $50$ nonzero positive pairings come from $e_1\pm e_j$ with $j>1$. For a spin weight $(1,\ldots,1,\pm1)/2$ exactly one root per pair $i<j$ has positive pairing among $e_i\pm e_j$. There are $\binom{26}{2}=325$ such pairs. A change of theta characteristic can therefore alter the spinor coefficient by an arbitrary quadratic character. Triviality for every choice would be too strong. For the nonminuscule coweight $e_1+e_2$, pairing with $e_1+e_2$ gives $2$ and the simple-pole proof fails.
\clearpage
\paragraph{The functor at the moving point.}
Work in presentable D-module categories. Write $\mathrm{1}$ for the !-tensor unit on $C$, $p:\mathcal G\to C$ for the framed one-point Grassmannian and $e$ for its unit section. Let $S$ be the image of $T$ under the normalized spherical functor above. Put
\[
 \Phi:\mathcal D\to\mathrm{DMod}_{1/2}(\mathcal G),\qquad
 \Phi(M)=e_*M\ast S,\qquad K=\Phi(\mathrm{1}).
\]
Here $\ast$ denotes the right convolution action of \cite[\S\S1.5.1--1.5.3]{II}, via the monoidal passage to the non-renormalized category. The relative action is $\mathcal D$-linear, with scalars acting by $p^!$ and !-tensor. Convolving the unit section gives the underlying framed kernel. We use the singleton functor of the monoidal factorization equivalence, including its specialization to each point. Indeed base change of the singleton module functors along $x^!:\mathcal D\to\Vect$ takes $T\otimes\mathrm{1}$ to $T$ \cite[\S\S B.11.6--B.11.8]{II}, takes the section to the point unit and commutes with the action on the framed category. To see this base change on the framed side, tensor the linear adjunction $x_*\dashv x^!$ with the framed category over $\mathcal D$. Its unit stays invertible, and its projector is action by $x_*\C$. By proper base change and projection formula this is $i_{x,*}i_x^!$ for the inclusion of the fiber. Kashiwara therefore identifies the resulting category with the fiber category, with restriction $i_x^!$. Thus the exceptional curve fibers of $K$ are the fixed-point kernels of page~\pageref{satsec}.

\paragraph{Compactness.}
The maps $\mathrm{1}_{\rm sph}\to S\ast S^r$ and $S^r\ast S\to\mathrm{1}_{\rm sph}$ from representation duality exhibit $-\ast S^r$ as the right adjoint to $-\ast S$. Both act continuously. The gerbe is split at $e$ by the unit, and $e_*\dashv e^!$ is the closed-section adjunction with continuous right adjoint. Hence
\[
 R_\Phi(N)=e^!(N\ast S^r).
\]
By adjunction against filtered colimits $\Phi$ preserves compact objects. In particular $K$ is compact since $\mathrm{1}$ is. On the ind-scheme this means bounded coherent at a finite stage. Indeed the category is the colimit over finite stages along fully faithful closed pushforwards preserving compacts (their !-pullbacks are continuous). Stage compacts generate, and finite cones and retracts can be taken at one common stage.

\paragraph{Support without assuming holonomicity.}
Off the closed orbit $i:Y\hookrightarrow\mathcal G$ every exceptional curve fiber vanishes. Work on a finite stage containing $Y$ and supporting $K$. Off $Y$ take affine opens trivializing the root gerbe over a curve affine $W$ with étale coordinate $t$. Embed each as a closed subscheme of $W\times\mathbb A^n$ using algebra generators. By Kashiwara and proper base change the pushed complex is coherent and restricts exceptionally to zero at $t=c$ for all $c\in\C$. In left modules this restriction is the cone of $t-c$ up to shift, since the level set is a disjoint union of smooth fibers. Thus on each cohomology of affine sections every $t-c$ is invertible. A nonzero vector generates a copy of $\C(t)$, by factoring polynomials. This contradicts countable dimension by D-coherence, since the $1/(t-c)$ are linearly independent. Hence $K$ is supported on $Y$, as is every $\Phi(M)=p^!M\otimes^!K$.

\emph{Failure test.} On $\mathbb A^1$ the nonzero differential module $\C(t)$ with its usual derivation has zero exceptional fiber at every closed point, since every $t-c$ is invertible.
\clearpage
\paragraph{Reduction to the curve.}
Let $I$ be retwisting by (5) on $Y$ followed by $i_*$. This continuous fully faithful functor identifies ordinary D-modules on $Y$ with the supported category. Write $\Phi=I\Phi_Y$. In the framing $Y=C\times H/P_\lambda$. Positive loops act on the orbit through evaluation, and coordinate changes fix the coweight section and commute with constant $H$. Let $j:C\times B\hookrightarrow Y$ be the product open for the big cell $B\simeq\mathbb A^r$ containing that section. Set
\[
 F=j^!\Phi_Y,\qquad E(N)=N\mathbin{\otimes_{\rm ext}}\mathrm{1}_B,
 \qquad L(M)=M\otimes^!U .
\]
Here $U$ is the exceptional pullback of $\Phi_Y(\mathrm{1})$ to the coweight section. The root (5) is equivariant. Pull back the resulting ordinary $H$-equivariance isomorphism using a section of $H\to H/P_\lambda$ on $B$ and the coweight section. This gives $F(\mathrm{1})\simeq E(U)$ before knowing $U$ lisse. Here $\mathrm{1}_B$ denotes the !-unit. By linearity $F\simeq EL$ as module functors.

Continuous fully faithful embeddings reflect compactness by testing maps into filtered colimits in their image. This applies to $I$ and to $E$. For the latter use the product formula since $\mathrm{1}_B$ is compact and its derived endomorphisms are $H^\bullet_{\DR}(B)=\C$ in degree zero. Compute first on compact generators, then extend by colimits. Also $j^!$ preserves compactness since its right adjoint $j_{\DR,*}$ is continuous for this quasi-compact open. Consequently $\Phi_Y$, $F$ and finally $L$ all preserve compactness.

\paragraph{First proof of perfection.}
This is the identity-map case of Gaitsgory's universal local acyclicity (ULA) criterion \cite[Definition 3.4.2, Proposition 3.4.10]{Ker}. Use left crystals \cite[\S\S2.4, 5.5]{Crys} normalized so that $\mathrm{1}$ becomes $\OO_C$ and !-tensor gives derived $\OO_C$-tensor with diagonal connection. Write $D_C$ for the sheaf of differential operators and $V$ for the underlying $\OO_C$-complex of $U$. Test $L$ on the compact free left module $D_C$. There is a left $D_C$-linear isomorphism
\[
 D_C\otimes_{\OO_C,\mathrm{right}} V \ \xrightarrow{\ \sim\ }\
 (D_C\otimes_{\OO_C,\mathrm{left}} U)_{\rm diag},\qquad
 P\otimes v\longmapsto P\cdot(1\otimes v).
\]
The subscripts give the scalar action on $D_C$. The target is $L(D_C)$. The map respects balancing, and its associated graded for operator order is the identity by Leibniz. The order filtrations are exhaustive and locally split on the indicated scalar sides, so the argument works termwise for complexes.

Locally $D_C$ is free on the right over $\OO_C$ with basis the powers of a coordinate derivation. Hence the cohomologies on the left are $D_C\otimes_{\OO_C}\mathcal H^a(V)$. The free module is compact since maps from it compute quasi-coherent derived sections on the quasi-compact separated curve. By compactness on the right these cohomologies vanish outside a finite range and are locally finitely generated over $D_C$. Faithful flatness gives boundedness of $V$. Write local generators as finite sums of pure tensors. Their second factors generate $\mathcal H^a(V)$ over $\OO_C$, since induction kills the quotient by their span and is faithful. Thus $V$ is bounded coherent, hence perfect on the smooth curve.

\clearpage
\paragraph{Second proof and audit of the adjunction.}
This argument uses the same reduction but bypasses the free module test. For a $\mathcal D$-linear functor $A$ with right adjoint $R$ the comparison to test is
\[
 M\cdot RN\longrightarrow R(M\cdot N),
\]
adjoint to $A(M\cdot RN)\simeq M\cdot ARN\to M\cdot N$ via the counit. We verify these specific maps. For $e_*$ this is $M\otimes^! e^!N\to e^!(p^!M\otimes^!N)$, the !-pullback isomorphism since $pe={\rm id}$. Its mate is the proper projection formula followed by the counit. For convolution the unit and counit above act over $C$, so the comparison is the module constraint for $-\ast S^r$ by the triangles. Thus $\Phi\dashv R_\Phi$ is a module adjunction.

For the supported category and the open cell we obtain
\[
 R_{\Phi_Y}\simeq R_\Phi I,\qquad R_F\simeq R_\Phi I j_{\DR,*},\qquad R_L\simeq R_F E .
\]
Indeed $\Hom(\Phi_Y M,N)\simeq\Hom(\Phi M,IN)$ by full faithfulness. The embedding $I$ is linear by the proper projection formula and the root equivalence. For $j$, tensor the open adjunction on the flag variety with the identity of $\mathcal D$. This proves linearity including the adjunction maps without a general nonproper projection formula. Finally
\[
 \Hom(LM,N)\simeq\Hom(FM,EN)\simeq\Hom(M,R_F EN).
\]
In each fully faithful step the unit is inherited and the counit maps under the embedding to the old counit on its image. Thus the displayed comparisons remain invertible. In particular $R_L(M)\simeq M\otimes^!R_L(\mathrm{1})$ with the canonical module structure. Put $W=R_L(\mathrm{1})$. Evaluating the linear unit and counit at $\mathrm{1}$ gives
\[
 \eta:\mathrm{1}\to U\otimes^!W,\qquad
 \epsilon:W\otimes^!U\to\mathrm{1}.
\]
Their values at $M$ are $M\otimes^!\eta$ and $M\otimes^!\epsilon$. Thus the adjunction triangles at $\mathrm{1}$ say precisely that $(U\otimes^!\epsilon)(\eta\otimes^! U)={\rm id}_U$ and $(\epsilon\otimes^! W)(W\otimes^!\eta)={\rm id}_W$. Forgetting to $\OO_C$-complexes is symmetric monoidal in the stated normalization, so $V$ is perfect again. Compare \cite[Example B.4.3, Propositions B.4.4 and B.5.1]{Ras}.

\emph{Failure test.} Continuity alone does not formally imply linearity. In $\mathbb N$-graded complexes (auxiliary grading, tensor by addition), tensoring by a line of grading one has continuous right adjoint $R(N)_a=N_{a+1}$. It kills the unit but takes that line to the unit. Thus it cannot be tensoring by its value on the unit. This example tests the formal inference outside the D-module setting.
\clearpage
\paragraph{From perfection to lissity.}
For $x\in C$, first restrict to the curve fiber and then to the coweight point. Transitivity of !-pullback identifies the result with $x^!U$, whose underlying complex is $k(x)\otimes^{\mathbb L}_{\OO_C}V$ in our normalization. These are lines in a common degree by fixed-point Satake and smoothness of the closed orbit of fixed dimension. In a finite free model at a closed point, cancel every unit entry of a differential. The remaining differentials vanish modulo the maximal ideal, so just one free summand of rank one remains. This holds locally and the opens cover $C$. The single cohomology line inherits its flat connection. Translates of the big cell give lissity on $Y$. Since $H/P_\lambda$ is simply connected, this local system is pulled back from $C$. The stabilizer in positive loops is connected, being an extension of a parabolic by a pro-unipotent group. Thus strong equivariance adds no component-group character. Write $U$ also for the resulting curve line with the shift removed.

\emph{Failure test.} Even compact holonomic objects can have the required exceptional fibers and a singularity. For the open $b:C-\{x\}\hookrightarrow C$ and closed $a:\{x\}\hookrightarrow C$, the Verdier dual of $b_!\C\oplus a_*\C$ has line costalks in degree zero but is singular since the original has zero specialization to a nearby point.

\paragraph{Finite order from the diagonal.}\label{diagonal}
For each label $T$ remove the unknown line $U$ before applying any assertion of geometric origin. Define
\[
  \HH_T^0(N)=({\rm id}\otimes ((U^{-1})^!\otimes^!\,{-}))\HH_T(N).
\]
We first check that $\HH_T^0$ preserves local bounded holonomicity and geometric origin. In frames, removal of $U$ leaves the shifted constant coefficient in (5). This identification descends in the orbit root. The action and projection pullbacks of the constant coefficient differ by a locally constant scalar equal to one on the identity section. Positive loops have connected fibers and the statement can be tested on finite jets. The degree shift is fixed and there are no negative self-extensions of an ordinary line. Changes of coordinate are already included in the orbit and root over $C$.

On the global single-modification stack the lattice quotients in (5) are intrinsic. The root (5) and the ratio of the two chosen bundle roots square to the same determinant by the two elementary modification sequences. Their comparison is a $\mu_2$-torsor. Thus in the bundle trivialization the remaining coefficient is a shifted finite line. It is a summand from a finite étale cover. On finite-type charts pullbacks, tensors and proper pushforwards preserve geometric origin by \cite[Proposition 5.1.7.1]{F}, as on page~5. The same holds with an extra curve factor. This proof uses the single-modification coefficient directly, so it never assumes that tensoring by $U^{-1}$ preserves geometric origin.

Take the nonzero $\delta_P$ of page~2 and choose $Q_0$ with $V_0=Q_0^!\delta_P\ne0$ by local holonomicity. Apply $\HH_T^0$ twice with independent variables, then pull back exceptionally to $Q_0\times\Delta(C)$. This bounded complex on $C$ is of geometric origin. Moving the two inserted lines outside the operations and applying (S2) exhibits
\[
                     V_0\otimes (U^{-2})^!
\]
as a retract. In fact the second operation leaves the first curve factor unchanged, and $\Delta^!$ tensors the two lines, both with the same sign. A nonzero cohomology of the bounded finite-dimensional $V_0$ gives a shifted copy of $(U^{-2})^!$ as a further retract.

On a dense open this rank-one system is a subquotient of smooth projective cohomology. Its character is algebraic on the Zariski closure of that monodromy since subquotient flags are preserved by the closure. The identity component is semisimple by \cite[Corollaire 4.2.9(a)]{Del}, so the character has finite image. The open surjects on $\pi_1(C)$. Thus $U^{-2}$ has finite order, and so does $U$. Restoring $U$ now proves geometric origin of the normalized kernel. This proof alone gives no bound of two.
\end{proof}
\clearpage
\paragraph{Sharpening to order dividing two.}\label{sharp}
We now prove the stronger bound for the line in (5). The remainder of this section is independent of the finite-order argument on page~\pageref{diagonal} and is not needed for Lemma~\ref{spectral}.

\begin{proof}[Proof of the quadratic bound]
\textit{Inverse modifications in families.}
Keep the first disk bundle framed. Write $F_\lambda=H/P_\lambda$ and $\pi:Y=C\times F_\lambda\to C$. Let $Z_2$ classify two successive modifications $0\to1\to2$ of type $\lambda$ at the \emph{same} moving point, and let $m:Z_2\to\mathcal G$ remember the composite. The first projection $q:Z_2\to Y$ is the flag bundle associated to the bundle at the graph after the first modification. Indeed a frame identifies the second orbit with $F_\lambda$ and changes of frame act through evaluation. Thus $Z_2$ is smooth and proper over $C$, of relative dimension $2r$. The map $m$ is proper into a separated finite stage.

Consider the Cartesian square on the underlying spaces for constructible sheaves
\[
\begin{array}{ccc}
 Y &\xrightarrow{\ s\ }& Z_2\\
 {\scriptstyle\pi}\downarrow &&\downarrow{\scriptstyle m}\\
 C &\xrightarrow{\ e\ }& \mathcal G .
\end{array}
\]
Over $e$ the final disk bundle is identified with the original one compatibly with the punctured-disk identification. The second modification must therefore be inverse to the first. Inversion carries type $\lambda$ to $-w_0\lambda=\lambda$ \cite[\S5.2.3]{BD}. In local frames the rule is $g\mapsto(g,g^{-1})$, with $g$ taken modulo right positive loops. Replacing $g$ by $gh$ gives $(gh,h^{-1}g^{-1})$, precisely the intermediate change of frame. Conversely a pair with product in the positive loops represents this pair after a final change of frame. This gives $s$ in families, with no residual stabilizer in the framed fiber. In particular $s$ is a section of $q$, regularly embedded in codimension $r$. We use no transversality of $m$ to $e$.
\clearpage
\paragraph{Which square root enters convolution.}
For a chain put $D_{ab}=\det_{\rm rel}(\Lambda_b,\Lambda_a)$ in the convention of (5). Using a common sufficiently deep sublattice $J$ write $d_a=\det(\Lambda_a/J)$. The canonical composition is
\[
 (d_1d_0^{-1})(d_2d_1^{-1})\longrightarrow d_2d_0^{-1}.
\]
Determinant transitivity for exact sequences makes this independent of $J$ and associative for three steps. Equivalently take the ratios of the three determinants of cohomology. This is the ordered multiplicative structure of the adjoint determinant. It splits on unchanged lattices and agrees with factorization at disjoint graphs by direct sum. Hence tensoring roots with this square map realizes the convolution comparison for the half-determinant gerbe \cite[\S5.2.1, Proposition 7.2.5, (7.11)]{GL}. Indeed the uniqueness in that proposition applies to the pullback to loops with its positive-loop splitting. This comparison precedes any orbit roots and needs no factorization trivialization of the Pfaffian.

Use the two copies of (5) on $Z_2$. The resulting root $R_{01}R_{12}$ of $m^*D_{02}$ is defined without an intermediate frame. Along $s$ the intersection lattice is unchanged under reversal and the two quotients exchange roles. With pullbacks from $C$ suppressed,
\[
 s^*(R_{01}R_{12})=R_{01}R_{10}
 \simeq(\det A_0\det A_1)^{-1}\kappa^{-2r}
 \simeq T_C^{-r}\kappa^{-2r}\simeq\OO_Y .                  \tag{6}
\]
Here $\det A_0\det A_1\simeq T_C^r$ comes from the perfect principal-part pairing. The target at the unit has the distinguished root of the identity determinant. Under (6) the ratio of square maps is in $\Gamma(Y,\OO_Y^\times)=\C^\times$ by connectedness and projectivity. Rescaling (6) by a constant makes it an isomorphism of roots. Thus the comparison $\mu_2$-torsor is trivial. A constant graded sign is harmless here. Over $\Gm$, multiplication by the coordinate as a square map on a trivial line would give a nontrivial comparison torsor.

\paragraph{Descent of the second coefficient.}
Let $p_2=\pi q$. Write $K_2$ for the twisted complex on $Z_2$ used before proper pushforward in the framed convolution. In the convolution diagram one pulls the two kernels to the space of chains with an intermediate frame and descends their product along the frame torsor. Their closed minuscule supports give precisely $Z_2$. In the root $R_{01}R_{12}$ it is
\[
                K_2\simeq p_2^*(U^{\otimes2})[b]
\]
for an integer $b$ in ordinary Betti conventions, with $U$ also denoting the corresponding local system. Indeed in a frame for the intermediate bundle the descended product is the product of the two orbit lines over $C$, up to the smooth pullback shifts. Both factors come from $C$. In the equivariant root, a change of intermediate frame acts on the second pullback line by a locally constant scalar. It equals one on the identity section and the positive loop fibers are connected. Equivalently check on connected jet groups, since the orbit action factors through evaluation and the congruence kernel is pro-unipotent. Inversion changes the \emph{argument} of this second copy of $S$. It does not apply Verdier duality to it.
\clearpage
\paragraph{The moving unit detects the square.}\label{squareproof}
By Riemann--Hilbert work with constructible complexes on the analytic spaces, using the unit root along $e$ and (6). This is legitimate on the bounded supports by the lissity just proved and proper pushforward. Put $P=Rm_*K_2$ with its target twist, and $\delta=e_*\C_C[2]$ as on page~\pageref{moving}. Since $T$ is irreducible and self-dual, the unit is a summand of $T\otimes T$. For example identify one factor with $T^\vee$ and use the identity and normalized trace on $\End(T)$. This works also for an alternating form. Applying the monoidal singleton functor with constant base unit, then acting on the framed unit, gives
\[
                 \delta\longrightarrow P\longrightarrow\delta
                 \quad\text{with composite }{\rm id}_\delta .
\]
Both arrows are over $C$. The equality survives forgetting equivariance. Computing on finite stages is sufficient since closed pushforward is fully faithful and the framed action of the spherical unit returns $\delta$.

Write $L=U^{\otimes2}$. Proper base change for $*$ and $!$ gives
\[
 e^*P\simeq R\pi_*\pi^*L[b],\qquad
 e^!P\simeq R\pi_*\pi^*L[b-2r].
\]
For the second formula use $s^!K_2\simeq s^*K_2[-2r]$ by purity for the embedding of smooth complex varieties with lisse coefficient. The orientation is canonical. Equivalently apply Verdier duality to proper base change. By adjunction the two nonzero degree-zero maps belong respectively to
\[
\begin{aligned}
 \Hom(\delta,P)&\simeq H^{b-2r-2}(Y,\pi^*L),\\
 \Hom(P,\delta)&\simeq H^{2r+2-b}(Y,\pi^*L^\vee).
\end{aligned}                                                     \tag{7}
\]
Indeed the first group uses $e_*\dashv e^!$ and $\pi^*\dashv R\pi_*$. The second uses $e^*\dashv e_*$ and $R\pi_!=R\pi_*\dashv\pi^!$ with $\pi^!\C_C=\C_Y[2r]$. The exponents sum to zero, so nonvanishing forces $b=2r+2$. Now the first space is $H^0(C,L)$ since the fibers of $\pi$ are connected. A nonzero horizontal section of a line on a connected curve trivializes it. Hence
\[
                         U^{\otimes2}\simeq\C_C .
\]
Equivalently the unit in degree $-2$ sees $H^{2r}(F_\lambda)$ under $e^*$ and $H^0(F_\lambda)$ under $e^!$, both constant lines. There is no need to split a derived direct image.

The square map in (6) is essential for this bound. If a comparison torsor with sign line $B$ on $Y$ remained, the first section would trivialize $\pi^*L\otimes B$. Pullback to the coweight section and squaring would then give only $U^{\otimes4}\simeq\C_C$. Equation (6) and the check of square maps remove $B$ itself.

Comparison with the bundle roots on the global correspondence introduces at most another $\mu_2$-torsor, since both are roots of the same relative determinant. All these lines are of geometric origin via finite étale covers.
\end{proof}
\clearpage
\paragraph{Independent check of the composition and its sign.}
The fixed-point calculation is due to Fontaine--Kamnitzer--Kuperberg \cite[\S4.3, proof of Theorem 4.5, pp.~25--26]{FKK}. Here is its relation to (7). Once the square is trivialized, take the constant generators in the two $H^0$ spaces of (7), dual to each other on the coefficient lines. The first arrow is the Gysin map of $s$ after pullback from $C$. The second is restriction to $s$ followed by integration along $\pi$. Indeed these are the adjunction maps defining (7). Their composite is cup product with the self-intersection class followed by integration, so its scalar is
\[
             \int_{F_\lambda} c_r(N_{Y/Z_2}|_{F_\lambda}) .
\]
This uses the Thom isomorphism for the complex normal bundle. The coefficient and its dual cancel by evaluation. These geometric generators need not equal the normalized splitting maps.

Since $s$ is a section, $N_{Y/Z_2}=s^*T_{Z_2/Y}$. The vertical tangent is the tangent of the reverse orbit, hence $A_1$ by the same lattice quotient as on page~\pageref{reldet}. Thus
\[
       N_{Y/Z_2}\simeq T_{Y/C}^\vee\otimes\pi^*T_C.
\]
On a fiber the curve factor is constant. The integral is $(-1)^r\chi(F_\lambda)$ by the top Chern class formula. Bruhat cells give $\chi(F_\lambda)=|W_H/W_{P_\lambda}|$, the orbit size of the weight. The vector orbit has $52$ signed basis vectors. The two spinor orbits each have $2^{25}$ sign patterns of fixed parity. Consequently the geometric composites are
\[
 \begin{array}{c|r|r|r}
  \text{label} & r & b & (-1)^r\chi(F_\lambda) \\ \hline
  \text{vector}&50&102&52\\
  \text{either half-spin}&325&652&-33\,554\,432
 \end{array}
\]
over $\C$. Rescaling one arrow gives a splitting. In particular the odd dimension of each spinor orbit contributes a scalar sign, never a character of the base. The proof of triviality above used the representation-theoretic splitting before this check.

\paragraph{Priority of the calculation.} Inversion and duality already appear in \cite[(11.10)]{MV} and \cite[\S\S1.5.4--1.5.5]{II}. The minuscule inverse fiber and signed intersection are explicit in \cite{FKK}. We make no priority claim for the quadratic bound. Formula (7) checks its descent over the moving curve.

\paragraph{Two tests of the scope.}
A character of order three on $C$ gives a line whose square has one-dimensional stalks everywhere and no global horizontal section. It cannot supply the moving summand of (7). Using the dual line for the second factor would incorrectly make this test pass. Conversely a nontrivial quadratic character passes the square test. As (5) predicts, changing the theta characteristic can change the spinor coefficient by just such a character. No preferred trivialization of $U$ follows.
\clearpage
\section{Prior work and verification}
\paragraph{What was already known.}
The symmetric-power vanishing test is classical. Frenkel--Ng\^o \cite[(3.1), Lemma 3.2 and Corollary 3.3]{FN} give the exterior-power calculation and the invariant-vector exception for averaging a Hecke eigensheaf. Gaitsgory \cite[\S2.4.4]{Bo} explicitly computes the spectral fiber as a symmetric power of cohomology in the general linear setting, with a strict rank inequality for total vanishing. See also \cite{V}. Thus neither the exponent mechanism nor its spectral interpretation is claimed here. The moving identity is likewise prior work \cite{FR}. Its applications (S1)--(S2) are formal. We use the diagonal retract and Deligne to avoid needing the sharp line bound.

The delta sheaf, pairing with an existing eigensheaf, and recovery by a final moving Hecke operation follow F\ae rgeman \cite[\S5.2]{F}. His Theorem 5.2.8.1 uses rigidity in Step 2 to select an isolated parameter. His existence theorem alone does not assert motivicity. Patrikis \cite{P} treats generalized Kuga--Satake lifts, explicitly including half-spin modifications for rigid systems (\arx{1407.1941}, p.~22, n.~15). Tang \cite{T} constructs examples in dimensions congruent to $0,1,7$ modulo eight, excluding $52$ from that range.

\paragraph{The Satake input.}
The local Pfaffian and its global Hecke formula are prior work \cite{BD,EFK}. For the relation to \cite{Re}, see \cite[\S9.2]{GL}. Zhao \cite[Appendix C.3.5--C.3.6]{Zhao} identifies problems in the general twisted Satake proof, including semisimplicity and the grading used for the fiber functor. We instead take the de Rham theorem in \cite{II} as input and prove the needed line assertion directly. This does not import a positive-characteristic equivalence or require a general classification of twisted Satake categories. 

Both lissity criteria are prior work \cite{Ker,Ras}. F\ae rgeman--Raskin \cite[longer version, \S2.2.2, n.~6]{FR} spell out the vector bundle consequence. Campbell--Raskin \cite[Lemma 6.3.1]{CR} prove preservation of \emph{almost} ULA by naive Satake. We apply the ordinary compactness criterion on the curve after passing to the framed orbit, without identifying almost ULA with ULA.

\paragraph{What is proposed here.}
For equal ranks and a known geometric vector system the exceptional locus is precisely the finite set of lifts, including the orientation ambiguity. Finite support of a perfect complex replaces an isolated component of the whole moduli stack. Thick generation at the residual gerbes and compactness on the curve give a simple motivic half-spin factor without asserting the motivicity of any specified eigenobject. We found no prior proof of this combination or its quintic application in the sources checked. Priority is provisional.

\paragraph{Reproducibility and limits.}
The Euler number of the blowup of $\PP^3$ along the genus-$76$ base curve of a generic pencil is $4+(2-2\cdot76)=-146$. A smooth fiber has Euler number $55$ and each node lowers it by one. Hence there are $110-(-146)=256$ singular fibers. After a degree-$m$ étale cover of the genus-$127$ curve the exponent is $681408m+1$. The companion script \texttt{Quintic-checks.py} checks the jet counts, line intersections, sign multiplicities, both half-spin parities, root and determinant characters, inverse cancellation, degree ranges, signed Euler numbers, genus-two tests, the linear algebra of (3), and finite models of (S1)--(S2).

\paragraph{Provenance.}
ChatGPT (OpenAI) generated most of the text and the verification code. The contributor reports no part personally checked and understood. The finite checks do not verify the categorical argument. The manuscript has not been refereed or formally verified.

\end{document}